\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Minimax estimation of the missing mass under an entropy constraint},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\EE}{\mathbb E}
\newcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert_2}
\title{Minimax estimation of the missing mass\\under an entropy constraint}
\author{Christopher D. Long}
\date{15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given $n$ independent draws from an unknown discrete distribution, how
accurately can one estimate the probability that the next draw reveals a new
symbol? We determine the asymptotic minimax mean squared error under a
Shannon entropy bound $h$. If $h/\log n\to\alpha$ and
$a=\min\{\alpha,1\}$, the risk multiplied by $n$ converges to
$W(2a)/2+W(2a)^2/4$, where $W$ is the principal Lambert function.
For fixed $h>0$ the risk is asymptotic to $h/(n\log n)$, and we give
three further terms in its reciprocal. A two-variable maximum approximates
the risk uniformly in the entropy budget. The worst-case risk of the
Good--Turing estimator exceeds the minimax risk by at most
$n^{-4/3+o(1)}$, including in the unrestricted problem.
For the lower bound we construct a prior under which the conditional
mean of the Good--Turing error is small. A gamma variable enforces the
fixed sample size, and polynomial interpolation matches a likelihood
score to the error on a growing range of counts.
\end{abstract}

\section{Introduction}

Let $N_i$ count occurrences of symbol $i$ in $n$ independent draws
from a probability vector $p$ on $\mathbb N$. The missing mass and
the singleton count are
\[
 M=\sum_i p_i\ind_{\{N_i=0\}},\qquad F_1=\sum_i\ind_{\{N_i=1\}}.
\]
The target $M$ is the conditional probability of a new symbol on the
next draw. It depends on the sample as well as on $p$. The classical
Good--Turing estimate is $F_1/n$~\cite{Good}.

We use natural logarithms and set $H(p)=-\sum_i p_i\log p_i$ with
$0\log0=0$. For $0\le h\le\infty$ define
\begin{equation}\label{eq:risks}
 R_n(h)=\inf_{\widehat M}\sup_{H(p)\le h}\EE_p(\widehat M-M)^2,
 \qquad
 G_n(h)=\sup_{H(p)\le h}\EE_p(F_1/n-M)^2 .
\end{equation}
The infimum allows all estimators based on the sample. Given the
counts, all sample orders are equally likely for every $p$, so conditioning
on counts and clipping to $[0,1]$ can only reduce risk. We impose
no bound on the number of symbols. The case $h=\infty$ includes
distributions of infinite entropy.

An entropy budget limits the mass that can lie in symbols of probability
about $1/n$. The number of such symbols may still grow with the sample size. This raises two questions. How does the difficulty
of estimating $M$ depend on the available mass at that scale? Can an
estimator that knows the budget substantially improve on $F_1/n$,
which uses no information about $h$?

\pagebreak
Write $L=\log n$. For $0\le u\le1$, let $\xi(u)$ be the nonnegative
solution of $\xi e^\xi=2u$, and put
\[
 \xi(u)=W(2u),\qquad \K(u)=\frac{\xi(u)}2+\frac{\xi(u)^2}4.
\]
Here $W$ denotes the principal Lambert function.

\begin{theorem}\label{thm:limits}
Let $T_n$ denote either $R_n$ or $G_n$. If $h_n/L\to\alpha\in[0,\infty]$,
then
\begin{equation}\label{eq:curve}
 \lim_{n\to\infty}nT_n(h_n)=\K(\min\{\alpha,1\}).
\end{equation}
For fixed $h>0$,
\begin{equation}\label{eq:fixed}
 \frac{h}{nT_n(h)}
 = L+\tfrac12\log L+\tfrac32+h
   -\frac{2h+1/3}{\sqrt L}
   +O_h\!\left(\frac{(\log L)^2}{L}\right).
\end{equation}
\end{theorem}

For example, a budget of $\tfrac12\log n$ gives the limiting constant
$\K(1/2)\approx0.363985$. Increasing the budget to $\log n$ already
gives the unrestricted constant $\K(1)\approx0.608037$. The zero
limit in~\eqref{eq:curve} when $h$ is fixed hides a change in the
size of the small probabilities that produce large risk.

\subsection{A uniform approximation}
Consider total mass $u$ in symbols of probability $x/n$ each, and
one further symbol of mass $1-u$. If $nu/x$ is an integer, the
entropy of this distribution is $\HH_L(u,x)$ below. Define
\begin{align}
 g(u)&=-(1-u)\log(1-u),\qquad g(1)=0,\notag\\
 \HH_L(u,x)&=u(L-\log x)+g(u),\label{eq:cost}\\
 J(u,x)&=u(1+x)e^{-x}-u^2 e^{-2x}.\label{eq:objective}
\end{align}
For sufficiently large $n$ put
\begin{equation}\label{eq:value}
 V_L(h)=\max\big\{J(u,x):0\le u\le1,\ (2L)^{-1}\le x\le1,\
                       \HH_L(u,x)\le h\big\}.
\end{equation}
The maximum permits real $nu/x$. Its domain is compact and contains
points with $u=0$. The cutoffs on $x$ are convenient for uniform estimates.

\begin{theorem}\label{thm:uniform}
Uniformly for $0\le h\le\infty$,
\begin{equation}\label{eq:uniform}
 V_L(h)-n^{-1/3+o(1)}\le nR_n(h)\le nG_n(h)\le V_L(h)+O(n^{-1}).
\end{equation}
In particular,
\[
 0\le\sup_{0\le h\le\infty}\big(G_n(h)-R_n(h)\big)
 \le n^{-4/3+o(1)} .
\]
\end{theorem}

The notation $n^{r+o(1)}$ in an error bound allows
$O_\varepsilon(n^{r+\varepsilon})$ for every $\varepsilon>0$, with
constants independent of $h$. The error in~\eqref{eq:uniform} is
absolute. For very small budgets it may exceed the main term.
We do not claim that the exponent $4/3$ is sharp.

\subsection{Previous work}
Rajaraman, Thangaraj, and Suresh~\cite{RTS} established the unrestricted
minimax rate $1/n$. Acharya, Bao, Kang, and Sun~\cite{ABKS} identified
the leading worst-case risk of Good--Turing and obtained a smaller
minimax constant for uniform laws of unknown support size.
Skorski~\cite[Theorems~2 and~3]{Skorski} gave the uniform exponential
approximation to Good--Turing risk used below and the same objective
$J$ under an alphabet-size bound. For an alphabet of size $m$, his
constraint on the two variables is $u\le mx/n$. Our entropy constraint
instead involves the log moment of the small probabilities.
Painsky~\cite{Painsky} studied improvements to Good--Turing through
generalized estimators. A uniform statement on worst-case risks
allows pointwise improvements.

Yi and You~\cite[Theorem~2.1]{YY} proved that the unrestricted minimax
constant is $\K(1)$, even for laws in any fixed positive relative
neighborhood of uniformity. Our lower bound uses their idea of varying
a Poisson mixing law and integrating a score against a smooth prior
\cite[Supplement, Section~S2.2]{YY}. We choose the mixing law along
a path determined by interpolation. A separate random intensity
allows the total mass in the small symbols to be strictly below one
and gives the multinomial likelihood exactly. The quantitative estimate
in~\eqref{eq:uniform} also applies at the unrestricted endpoint.

Berend, Kontorovich, and Zagdanski~\cite{BKZ} studied the largest
\emph{expected} missing mass under an entropy constraint.
For fixed $h>0$ its maximizing small probabilities are asymptotic to
$1/(n\log n)$~\cite{Long}. For estimation risk the scale in
\eqref{eq:value} is $1/(n\sqrt{\log n})$.
The reason for this difference appears in the first-order expansion
of the contribution per unit mass. For the expectation this is
$e^{-x}=1-x+O(x^2)$ in the exponential approximation. For the
diagonal part of the risk it is $(1+x)e^{-x}=1-x^2/2+O(x^3)$.
The count correction in~\eqref{eq:objective} also matters when
the mass $u$ increases. Section~\ref{sec:asymptotics} locates the
transition at $h$ of order $\sqrt{\log n}$.

\section{The upper bound}\label{sec:upper}
Put $x_i=np_i$, $f(x)=(1+x)e^{-x}$, $b(x)=e^{-x}$,
$A=\sum_i p_i f(x_i)$, and $B=\sum_i p_i b(x_i)$.

\begin{lemma}[Skorski~{\cite[Theorem~2]{Skorski}}]\label{lem:risk}
Uniformly in $p$,
\begin{equation}\label{eq:exp}
 n\EE_p(F_1/n-M)^2=A-B^2+O(n^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
We give the calculation to keep track of the count correction.
The diagonal contribution to the left side is
\[
 \sum_i p_i\big[(1-p_i)^{n-1}+x_i(1-p_i)^n\big].
\]
For each ordered pair $i\ne j$, put $v=p_i+p_j$. The two singleton
events, the mixed events and the joint absence event give
\[
 p_i p_j(1-v)^{n-2}
 \big[(n-1)-2n(1-v)+n(1-v)^2\big]
 =p_i p_j(1-v)^{n-2}(nv^2-1).
\]
The expansion is absolutely summable since the sum of absolute
cell errors before division by $n$ is at most $2n$. For $j=0,1,2$
and $0\le v\le1$,
\[
 |(1-v)^{n-j}-e^{-nv}|
 \le C n^{-1}(1+nv)^2 e^{-nv/2}
\]
for large $n$, by expanding $\log(1-v)$ for $v\le1/2$ and using
exponential decay otherwise. Also $nv^2(1-v)^{n-2}=O(n^{-1})$ and
$\sum_i p_i^2 e^{-2x_i}=O(n^{-1})$. Summing gives the claim.
\end{proof}

For $u>0$, $J_x=u e^{-x}(2u e^{-x}-x)$, whence
\begin{equation}\label{eq:envelope}
 \max_{x\ge0}J(u,x)=J(u,\xi(u))=\K(u),\qquad
 \K'(u)=e^{-\xi(u)} .
\end{equation}
In particular $\xi(1)<0.86$.

\begin{lemma}\label{lem:reduction}
For all sufficiently large $L$, if $0<u\le1$, $0<X\le L^2$ and
$u(L-\EE\log X)+g(u)\le h$, then
\[
 Q=u\EE f(X)-u^2(\EE b(X))^2\le V_L(h).
\]
For $h=\infty$ the hypothesis allows $\EE\log X=-\infty$.
\end{lemma}
\begin{proof}
Write $\xi=\xi(u)$, $\eta=L^{-1/4}$ and $a=\exp(L+(g(u)-h)/u)$,
with $a=0$ at infinite budget. For $a>0$ we have $\EE\log X\ge\log a$.
The tangent inequality for the negative square gives, for $y\ge0$,
\begin{equation}\label{eq:tangent}
 Q-J(u,y)\le u\big(\EE\phi_y(X)-\phi_y(y)\big),
 \qquad \phi_y(s)=(1+s-2u e^{-y})e^{-s}.
\end{equation}

\emph{Case 1.} Suppose $a>\xi+\eta$. Set $t=\xi+\eta/2$. Then
\[
 \PP(X>t)\ge\frac{\log(a/t)}{2\log L-\log t}
 \ge c\frac{\eta}{\log L}
\]
for an absolute $c>0$, since $\eta/2\le t\le1$.
The function $\phi_\xi$ attains its maximum at $\xi$ and
$\phi_\xi(\xi)-\phi_\xi(t)=\int_\xi^t(s-\xi)e^{-s}\dd s
\ge e^{-1}\eta^2/8$. Thus
\[
 \K(u)-Q\ge c' u\eta^3/\log L.
\]
Choose $v=u(1-5\log L/L)$ and $y=\max\{\xi(v),1/L\}$.
Since $g(v)\le v$,
\[
 \HH_L(v,y)\le v(L+\log L+1)\le u(L-2\log L)\le h.
\]
By~\eqref{eq:envelope} and $|J_{xx}(v,s)|=O(v)$ on $[0,1]$,
$J(v,y)\ge\K(u)-O(u\log L/L)$. This exceeds $Q$ for large $L$ because
$(\log L)^2/L^{1/4}\to0$.

\emph{Case 2.} Suppose $a\le\xi+\eta$. We claim $Q\le J(u,y)$
for $y=\max\{a,\xi\}$. For $y=\xi$ this follows from~\eqref{eq:tangent}.
Otherwise set $c_0=2u e^{-a}=\xi e^{\xi-a}<\xi<a$.
For large $L$, $a\le0.9$. We prove the supporting-line inequality
\begin{equation}\label{eq:logline}
 \phi_a(s)\le \phi_a(a)-a(a-c_0)e^{-a}\log(s/a)
 \qquad(0<s\le L^2).
\end{equation}
On $[c_0,1]$ the derivative with respect to $\log s$ is
$-s(s-c_0)e^{-s}$, which is decreasing. To the left of $c_0$ the
right side rises as $s$ decreases, and $\phi_a(s)\le\phi_a(c_0)$.
For $1\le s\le L^2$, $\phi_a(s)\le\phi_a(1)$ and
\[
 \phi_a(a)-\phi_a(1)
 =\int_a^1 (t-c_0)e^{-t}\dd t\ge e^{-1}(1-a)^2/2 .
\]
The line drops by at most $O(\eta\log L)=o(1)$ on $[a,L^2]$, since
$a-c_0\le2\eta$ and $a|\log a|$ is bounded. This proves~\eqref{eq:logline}.
Take expectations using $\EE\log X\ge\log a$ and apply~\eqref{eq:tangent}.

In this case $\HH_L(u,y)\le h$. If $y<(2L)^{-1}$,
then $u=\xi e^\xi/2=O(1/L)$. Replace $y$ by $1/L$ and increase
$u$ to $v=u(1+1/(4L))$. The first change saves at least $u\log 2$
in entropy and the second costs at most $(v-u)(L+\log L+1)$ because
$g'\le1$. The first change costs $O(u/L^2)$ in $J$ by the formula
for $J_x$, whereas $J_u(s,1/L)\ge1/2$ for $u\le s\le v$.
The resulting feasible pair proves the assertion.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:uniform}]
Retain the atoms with $0<x_i\le L^2$. The discarded terms in $A,B$
are $O((1+L^2)e^{-L^2})$. If the retained mass is zero, the
bound is immediate. Otherwise let $u$ be the retained mass, and let
$X$ take values $x_i$ with weights $p_i/u$ over retained indices.
Merging the discarded atoms can only decrease entropy, giving
$u(L-\EE\log X)+g(u)\le H(p)$. Apply Lemmas~\ref{lem:risk}
and~\ref{lem:reduction}.
\end{proof}

\paragraph{Rounding.} The relaxation of the integer number of symbols costs little for
Good--Turing. Indeed, if $(u,x)$ maximizes~\eqref{eq:value} and
$nu/x\ge1$, put $m=\lfloor nu/x\rfloor$ and $x'=nu/m$.
Use $m$ atoms of mass $u/m$ and one of mass $1-u$. Their entropy
is $\HH_L(u,x')\le h$, and $u|x'-x|\le 2x^2/n$. The extra atom
contributes $O(1/n)$ to $A,B$ since $s f(s)$ and $s b(s)$ are bounded.
Thus $nG_n(h)=V_L(h)+O(n^{-1})$ by Lemma~\ref{lem:risk}.
When $nu/x<1$, this follows already from $V_L(h)\le u<1/n$.
Such a law alone cannot give the minimax lower bound. If all its
probabilities and labels were given, $M$ would be known from the counts.

\section{A prior with an exact multinomial likelihood}\label{sec:prior}

We seek a prior under which Good--Turing has nearly the risk
$V_L(h)/n$ and has little room for improvement. If $Y$ is the count
vector, the Bayes rule is $\EE[M\mid Y]$. Its gain over Good--Turing is
\begin{equation}\label{eq:gain}
 \EE(F_1/n-M)^2-\EE(\EE[M\mid Y]-M)^2
 =n^{-2}\norm{\EE[F_1-nM\mid Y]}^2 ,
\end{equation}
where $\norm{\cdot}$ denotes the $L^2$ norm under the joint law.
We first arrange the risk and entropy bounds. In the next section
we choose the remaining parameters to control~\eqref{eq:gain}.

Fix a maximizer $(u,x)$ in~\eqref{eq:value}. Put $\delta=n^{-1/3}$.
We may assume $u>20\delta$ since otherwise $V_L(h)\le20\delta$.
Set
\begin{equation}\label{eq:parameters}
 m=\left\lfloor\frac{n(u-10\delta)}x\right\rfloor,\quad
 r=\frac{mx}{n},\quad b_*=r e^{-x},\quad d=\left\lceil\frac{6L}{\log L}\right\rceil .
\end{equation}
In particular $1\le m\le2nL$, $mx^2\le n$, and
$10\delta\le u-r\le10\delta+1/n$.

Draw a parameter $t$. Given $t$, let $X_1,\ldots,X_m$ be independent,
with probabilities $q_j(t)$ at the intensities
\[
 z_j=x(1+j/d),\quad 0\le j\le d,\qquad q_0(t)\ge1-2\delta.
\]
The grid index zero denotes $z_0=x$. We reserve symbol zero in the
sample space for an additional atom. Conditional on the intensities,
draw independent $Y_i\sim\Pois(X_i)$, $1\le i\le m$. Put
$S=\sum_i X_i$, $K=\sum_{i=1}^m Y_i$. Write $\PP_0$ for this
experiment before truncation.

Condition the \emph{joint} law on $K\le n$, set $Y_0=n-K$ and
let $Y=(Y_0,\ldots,Y_m)$. Given $Y$, independently of the other
variables, draw $Z$ with gamma shape $Y_0+1$ and rate one. Set
\[
 T=S+Z,\qquad p=(Z,X_1,\ldots,X_m)/T .
\]
Write $\PP$ and $\EE$ for the resulting law and its expectation.

\begin{lemma}\label{lem:exact}
Under $\PP$ the conditional distribution of $Y$ given $p$ is
multinomial with parameters $n,p$. Given $t,Y$, the $X_i$ have the
same product posterior as in the separate Poisson experiments.
Moreover $\EE[Z-Y_0\mid Y]=1$.
\end{lemma}
\begin{proof}
For fixed $t,X,Z$ the count weights on $\sum_{i=0}^m y_i=n$
are proportional to
\[
 \frac{e^{-Z}Z^{y_0}}{y_0!}
 \prod_{i=1}^m\frac{e^{-X_i}X_i^{y_i}}{y_i!}.
\]
The first factor is precisely the conditional gamma density at $Z$.
The sum of the weights is $e^{-T}T^n/n!$. Dividing gives the multinomial
law, which depends on the latent variables only through $p$. Conversely,
integrating $Z$ out gives a factor of one for each $y_0$.
The truncation event is determined by the observed small counts, so
posterior weights for $X$ given $t,Y$ still factor. The last assertion
is the gamma mean.
\end{proof}

Call an event negligible if its probability is $O_A(n^{-A})$ for
every fixed $A>0$, uniformly in the parameters under consideration.

\begin{lemma}\label{lem:typical}
The probability $\PP_0(K>n)$ is negligible. Under $\PP$, outside a
negligible event,
\begin{gather}
 |T-n|\le3\sqrt n L,\quad Y_0>1,\quad
 |M-b_*|\le6\delta,\quad H(p)\le h.\label{eq:typical}
\end{gather}
Furthermore,
\begin{equation}\label{eq:average}
 n\EE(F_1/n-M)^2=V_L(h)+O(\delta).
\end{equation}
\end{lemma}
\begin{proof}
Given $t$ under $\PP_0$, the pairs $(X_i,Y_i)$ are independent.
Both $X_i$ and $X_i\ind_{\{Y_i=0\}}$ take values in intervals of length
at most $2x$. Their means differ from $x$ and $xe^{-x}$, respectively,
by at most $2\delta x$. For the second assertion use that $z e^{-z}$
has derivative bounded in absolute value by one on $[0,\infty)$.
Since $mx^2\le n$, Hoeffding's inequality~\cite{Hoeffding} bounds the
probability of a deviation $n\delta$ for either sum by
$2\exp(-n\delta^2/2)$. Thus, outside a negligible event,
\begin{equation}\label{eq:small}
 0\le S/n-r\le3\delta,\qquad
 \left|\frac1n\sum_{i=1}^m X_i\ind_{\{Y_i=0\}}-b_*\right|\le4\delta .
\end{equation}
Given $X$, $K$ is Poisson of mean $S\le2n$, and
$|K-S|\le\sqrt n L$ with negligible failure probability. As
$r\le1-10\delta$ and $\sqrt n L=o(n\delta)$, this proves the
truncation estimate. All these events still hold with negligible
failure probability after conditioning. Given $Y$, we likewise have
$|Z-Y_0|\le2\sqrt n L$ except on a negligible event. For both tail
bounds, the centered log moment generating functions are bounded by
$C n\lambda^2$ for $|\lambda|\le1/2$, from the formulas
$S(e^\lambda-1-\lambda)$ and $(Y_0+1)(-\lambda-\log(1-\lambda))$.
Taking $\lambda$ of order $\pm L/\sqrt n$ with a sufficiently small
constant gives tails $O(e^{-cL^2})$.

Consequently $|T-n|\le3\sqrt n L$ and $Y_0>1$ on the joint good
event. Dividing the second sum in~\eqref{eq:small} by $T$ instead
of $n$ yields the assertion about $M$. For $v=S/T$ we have
$r-\delta\le v\le r+4\delta\le u-6\delta$.
The entropy at fixed mass $v$ in $m$ cells is largest when they are
equal. Hence
\[
 H(p)\le v\log(m/v)+g(v)=\HH_L(v,x)+v\log(r/v).
\]
The last term is at most $r-v\le\delta$. For $s=u-v\ge6\delta$,
subadditivity of $-z\log z$ gives $g(v)-g(u)\le-s\log s$, including
when $u=1$. It follows that
\[
 \HH_L(u,x)-\HH_L(v,x)\ge s(L+\log s-\log x)>\delta
\]
for large $n$. Thus the entropy bound holds even when $u$ approaches one.

Finally $np_0=n(1-v)\ge6n\delta$ and
\[
 \sum_{i=1}^m |np_i-x|
 \le |n/T-1|S+S-mx=O(n\delta).
\]
The functions $s f(s)$ and $s b(s)$ have bounded derivatives, so
$A=u f(x)+O(\delta)$ and $B=u b(x)+O(\delta)$ on this event.
These last bounds concern functions of $p$ alone and $0\le A,B\le1$.
Averaging~\eqref{eq:exp} over the marginal prior on $p$ gives
\eqref{eq:average}. This uses the full likelihood in
Lemma~\ref{lem:exact}, without conditioning it on the good event.
\end{proof}

\section{A score for the normalized error}\label{sec:score}

For a small atom define
\begin{equation}\label{eq:D}
 D(z,k)=\ind_{\{k=1\}}-z\ind_{\{k=0\}}-b_*(k-z).
\end{equation}
If $Y'\sim\Pois(z)$, then $\EE D(z,Y')=0$.
The coefficient $b_*$ is chosen because of the exact identity
\begin{align}
 F_1-nM={}&\sum_{i=1}^m D(X_i,Y_i)+b_*(Z-Y_0)
       +(T-n)(M-b_*)\notag\\
 &+\ind_{\{Y_0=1\}}-Z\ind_{\{Y_0=0\}}.\label{eq:normalization}
\end{align}
Indeed the sum of the uncorrected errors over all cells is $F_1-TM$,
and $K-S=Z-Y_0-(T-n)$. The term $T-n$ can fluctuate on the
$\sqrt n$ scale. In~\eqref{eq:normalization} it multiplies the
small difference $M-b_*$. We next control the first term by
constructing a path of mixing probabilities.

\begin{lemma}\label{lem:path}
For a probability vector $q$ on the grid, let $v=v(q)$ solve
\begin{equation}\label{eq:match}
 \sum_{j=0}^d v_j e^{-z_j} z_j^k
 =\sum_{j=0}^d q_j e^{-z_j} z_j^k D(z_j,k),\qquad 0\le k\le d .
\end{equation}
The solution is unique and linear in $q$. Uniformly in $q$ and $x$,
\[
 \sum_j |v_j|\le e^{Cd},\qquad
 |\sigma(q)|\le n^{-6+o(1)},\qquad \sigma(q)=\sum_j v_j .
\]
For some $w$ with $w^{-1}=n^{1/3+o(1)}$ there is a differentiable path
of probabilities on $[-w,w]$ satisfying
\begin{equation}\label{eq:path}
 q'=v(q)-\sigma(q)q,\qquad q_0\ge1-2\delta,\quad
 \min_j q_j\ge\frac{\delta}{2(d+1)} .
\end{equation}
\end{lemma}
\begin{proof}
Divide row $k$ of~\eqref{eq:match} by $x^k$. The resulting moments
of the weights $v_j e^{-z_j}$ are at nodes $1+j/d$, with right
sides bounded by $(d+4)2^d$. To recover the $j$th weight, apply
this moment functional to the $j$th Lagrange basis polynomial.
The sum of the absolute values of its coefficients is at most
\[
 \frac{3^d d^d}{j!(d-j)!}\le(6e)^d.
\]
Indeed each numerator factor has coefficient sum at most three
and the absolute denominator is $j!(d-j)!/d^d$. The factors
$e^{z_j}\le e^2$ then give the asserted uniform bound.

Divide~\eqref{eq:match} by $k!$ and sum. Extending the left side
to all counts gives $\sigma(q)$, whereas the extended right side
vanishes by centering. Hence
\[
 |\sigma(q)|\le\sum_{k>d}\frac{2^k}{k!}(e^{Cd}+k+4)
              \le n^{-6+o(1)}.
\]
Here $d=o(L)$ and $d\log d=(6+o(1))L$. In particular, for each
fixed integer $j\ge0$,
\begin{equation}\label{eq:tail}
 \sum_{k>d}(1+k)^j\frac{2^k}{k!}\le n^{-6+o(1)}
\end{equation}
by Stirling's formula and the ratio of consecutive terms.

Start at mass $1-\delta$ on $z_0$ plus mass $\delta$ spread
uniformly over the grid. The vector field in~\eqref{eq:path} is
polynomial and preserves the hyperplane of total mass one.
Its $\ell^1$ norm on the simplex is at most $e^{C_1d}$ for an
absolute $C_1$. Put
\[
 w=\frac{\delta}{4(d+1)e^{C_1d}}.
\]
Up to a first exit in either direction, the displacement in
$\ell^1$ is at most $\delta/(4(d+1))$. This precludes exit and
ensures continuation throughout $[-w,w]$, with the claimed bounds.
\end{proof}

\begin{lemma}\label{lem:projection}
There is a choice of the law of $t$ and $q(t)$ in Section~\ref{sec:prior}
for which
\[
 \norm{\EE\left[\sum_{i=1}^m D(X_i,Y_i)\,\middle|\,Y\right]}
 \le n^{1/3+o(1)} .
\]
\end{lemma}
\begin{proof}
Use the path of Lemma~\ref{lem:path}. Before truncation take the density
\[
 \psi(t)=w^{-1}\cos^2(\pi t/(2w)),\qquad |t|\le w.
\]
Set $s_t(z_j)=q_j'(t)/q_j(t)$ and $U=\sum_{i=1}^m s_t(X_i)$.
The following integration by parts is the score identity underlying
the van Trees method~\cite{GL}. The cosine prior also occurs
in~\cite[Supplement, Section~S2.2]{YY}. For each possible count
vector $Y$, differentiate $\psi(t)\prod_i q_{j_i}(t)$ and integrate
over $[-w,w]$. The boundary terms vanish. Multiply by the likelihood
for the grid configuration $(j_1,\ldots,j_m)$ and sum. Neither that
likelihood nor the truncation indicator depends on $t$ for a fixed
configuration. We obtain
\begin{equation}\label{eq:score}
 \EE[U\mid Y]=-\EE[\psi'(t)/\psi(t)\mid Y],\qquad
 \norm{\EE[U\mid Y]}\le
 \frac{\pi}{w\sqrt{\PP_0(K\le n)}}.
\end{equation}
The inequality uses conditional Jensen and
$\int_{-w}^w(\psi')^2/\psi\dd t=\pi^2/w^2$.
There is a single normalizer for truncation of the joint law.

To compare the scores, put
\[
 R_t(k)=\EE_0[s_t(X_i)-D(X_i,k)\mid t,Y_i=k].
\]
It is centered under $\PP_0$ given $t$, since $\sum_j q'_j=0$
and $D$ is centered given the intensity. For $k\le d$,
\begin{align*}
 R_t(k)&=
 \frac{\sum_j(q_j'-q_j D(z_j,k))e^{-z_j}z_j^k}
      {\sum_j q_j e^{-z_j}z_j^k}
 =-\sigma(q)
\end{align*}
by~\eqref{eq:match} and~\eqref{eq:path}. For the other counts
$|R_t(k)|\le n^{1/3+o(1)}+k+4$ since $\max_j|s_t(z_j)|$
is at most $2(d+1)e^{C_1d}/\delta$. Thus~\eqref{eq:tail} gives
$\EE_0[R_t(Y_i)^2\mid t]\le n^{-6+2/3+o(1)}$. Independence
given $t$ before truncation yields
\[
 \EE\left(\sum_{i=1}^m R_t(Y_i)\right)^2
 \le\frac{m\, n^{-6+2/3+o(1)}}{\PP_0(K\le n)}=o(1).
\]
Finally, Lemma~\ref{lem:exact} gives
$\EE[U-\sum_i D(X_i,Y_i)\mid t,Y]=\sum_i R_t(Y_i)$.
Conditioning again on $Y$ and using~\eqref{eq:score} proves the lemma.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:uniform}]
In~\eqref{eq:normalization}, the conditional mean of $Z-Y_0$ given
$Y$ is one. By~\eqref{eq:typical} the product term has $L^2$ norm
$O(\sqrt n L\delta)+o(1)$ and the two terms involving indicators of
$Y_0\le1$ have norm $o(1)$. To justify these assertions on the
exceptional event, apply Cauchy--Schwarz to the squares, using
$S\le2n$, $0\le M,b_*\le1$ and $\EE Z^4\le(n+4)^4$ by the gamma law.
By Lemma~\ref{lem:projection} and contraction of conditional expectation,
\[
 \norm{\EE[F_1-nM\mid Y]}\le n^{1/3+o(1)}.
\]
Write $\mathcal B$ for the Bayes risk under the entire prior.
Equations~\eqref{eq:average} and~\eqref{eq:gain} give
$n\mathcal B\ge V_L(h)-O(\delta)-n^{-1/3+o(1)}$.
Every clipped rule has prior risk at most its worst-case risk
on the entropy class plus $\PP(H(p)>h)$. Taking infima yields
$R_n(h)\ge\mathcal B-\PP(H(p)>h)$. The probability is negligible
by Lemma~\ref{lem:typical}, completing the proof.
\end{proof}

\section{Dependence on the entropy budget}\label{sec:asymptotics}
Throughout this section $T_n$ stands for either risk in~\eqref{eq:risks}.

\begin{proof}[Proof of~\eqref{eq:curve}]
Since $x\le1$ and $g\ge0$, each feasible $u$ satisfies $u\le h/L$.
By~\eqref{eq:envelope},
$V_L(h)\le\K(\min\{1,h/L\})$. If $h_n/L\to\alpha>0$,
every fixed $0<u<\min\{1,\alpha\}$ with $x=\xi(u)$ is eventually
feasible. Take the supremum, use continuity and apply
Theorem~\ref{thm:uniform}. For $\alpha=0$ the upper bound suffices.
\end{proof}

\begin{corollary}\label{cor:interior}
Suppose $h_n=\alpha L+\beta+o(1)$ with $0<\alpha\le1$.
Set $z=\xi(\alpha)$ and $C_\alpha=\beta+\alpha\log z-g(\alpha)$.
Then
\[
 nT_n(h_n)=\K(\alpha)+\frac{e^{-z}}{L}
 \begin{cases}
 C_\alpha,&0<\alpha<1,\\
 \min\{0,C_1\},&\alpha=1
 \end{cases}
 +o(L^{-1}).
\]
For $h\ge L-\log\xi(1)$ and large $n$, $V_L(h)=\K(1)$ exactly.
\end{corollary}
\begin{proof}
Any maximizing pair satisfies $u\to\alpha$ by strict increase
of $\K$ and the bound $u\le h_n/L$. Then $x\to z$ by the unique
maximum of $J(\alpha,\cdot)$ on $[0,1]$. Feasibility gives
$L(u-\alpha)\le C_\alpha+o(1)$, and at $\alpha=1$ we also have
$u\le1$. Substitute these upper bounds into the increasing
function $\K$ and use~\eqref{eq:envelope}. In the interior,
$\HH_L(u,z)=h_n$ has a root near $\alpha$ by local strict increase
and continuity, with $L(u-\alpha)=C_\alpha+o(1)$. Since
$J_u(\alpha,z)=e^{-z}$, this gives the matching lower estimate.
At $\alpha=1$ take $x=z$ and
$u=1+(\min\{0,C_1\}-\varepsilon)/L$ with fixed $\varepsilon>0$.
This pair is eventually feasible since $g(u)\to0$. Let
$\varepsilon\downarrow0$ in the lower estimate.
Theorem~\ref{thm:uniform} transfers the result to both risks.
Finally $(1,\xi(1))$ is feasible at the stated threshold.
\end{proof}

\begin{theorem}\label{thm:transition}
Fix $h_0,C>0$. Uniformly for $h_0\le h\le C\sqrt L$,
put $c=h/\sqrt L$ and $z=c+\sqrt{1+c^2}$. Then every maximizing
pair in~\eqref{eq:value} satisfies $\sqrt L x=z+o(1)$, and
\begin{equation}\label{eq:transition}
 \frac{h}{nT_n(h)}
 =L+h+\tfrac12\log L+1-\log z+\tfrac12 z^2-2cz+c^2+o(1).
\end{equation}
\end{theorem}
\begin{proof}
For each admissible $x$, both $J$ and $\HH_L$ are strictly increasing
in $u$ for $0\le u\le h/L$ once $L$ is large. Optimization in $u$
therefore gives $\HH_L(u,x)=h$ and
\begin{equation}\label{eq:uscale}
 u=\frac hL\big(1+O(\log L/L)\big)
\end{equation}
uniformly, since $g(u)\le u$ and $-\log x\le\log(2L)$.
Along this constraint $u'=u/(x[L-\log x+g'(u)])$, so the derivative
of $J$ in $x$ has the sign of
\[
 1+x-2u e^{-x}-x(x-2u e^{-x})[L-\log x+g'(u)] .
\]
This is positive at $1/(2L)$ and negative at $1$. At a maximum
it vanishes, whence $x>2u e^{-x}$ and
$x(x-2u e^{-x})=O(1/L)$. Since $u=O_C(L^{-1/2})$, this implies
$x=O_C(L^{-1/2})$. With $y=\sqrt L x$ the equation becomes
$y(y-2c)=1+O_C(L^{-1/2})$, uniformly by~\eqref{eq:uscale}.
The negative root stays away from zero for bounded $c$, giving
$y=z+O_C(L^{-1/2})$.

Use the identity
\[
 \frac h{J(u,x)}
 =\frac{L-\log x+g(u)/u}{(1+x)e^{-x}-u e^{-2x}} .
\]
The numerator is $L+\tfrac12\log L-\log z+1+o(1)$.
The reciprocal of the denominator is
$1+u+x^2/2-2ux+u^2+O_C(L^{-3/2})$. Multiplication gives
\eqref{eq:transition} for $V_L(h)$ since $Lu=h+O_C(\log L/\sqrt L)$.
We have $V_L(h)\sim h/L$ uniformly here. Consequently replacing
$V_L(h)$ by $nT_n(h)$ in the reciprocal costs at most
$O(L^2/h)n^{-1/3+o(1)}$ by Theorem~\ref{thm:uniform}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:fixed}]
For fixed $h>0$ the preceding proof gives $x=L^{-1/2}+k/L$
with $k=O_h(1)$. The constraint and objective yield, respectively,
\begin{align*}
 \frac{uL}h
 &=1-\frac{1+\frac12\log L}{L}
   +\frac{k}{L^{3/2}}+O_h\!\left(\frac{(\log L)^2}{L^2}\right),\\
 \frac{J(u,x)}u
 &=1-\frac{1/2+h}{L}
   +\frac{1/3-k+2h}{L^{3/2}}+O_h\!\left(\frac{\log L}{L^2}\right).
\end{align*}
For the first expansion use $-\log x=\tfrac12\log L-k/\sqrt L+O_h(1/L)$
and $g(u)/u=1+O_h(1/L)$. For the second use
$(1+x)e^{-x}=1-x^2/2+x^3/3+O(x^4)$.
The $k$ terms cancel in the product. Inverting and applying the
same error estimate as in Theorem~\ref{thm:transition}
proves~\eqref{eq:fixed}, completing Theorem~\ref{thm:limits}.
\end{proof}

\subsection{The accuracy of the approximation}
The two errors in the lower bound explain the exponent in
Theorem~\ref{thm:uniform}. Moving a fraction $O(\delta)$ of the mass
and allowing for the entropy constraint costs $O(\delta)$ in scaled
risk. The integration by parts costs $n^{-1+o(1)}\delta^{-2}$ at
the chosen interpolation degree. Balancing the two gives
$\delta=n^{-1/3}$. Determining the sharp order of $G_n(h)-R_n(h)$
remains a separate question, even at $h=\infty$.

The scalar optimization is more accurate for $G_n(h)$ than our
present lower bound for $R_n(h)$, as the rounding argument in
Section~\ref{sec:upper} shows. The difficulty is statistical. With
one distinguished symbol and $m$ equally likely small symbols of
known total mass $u$, knowledge of $m$ and $u$ makes the unobserved
mass among the small symbols exactly $u(1-D/m)$, where $D$ of them
have appeared. Along the path in~\eqref{eq:path} only a vanishing fraction
of the small intensities is perturbed on average, yet their unknown
values still contribute to the risk. A sharper lower bound would have to reduce the cost of these
perturbations or use a different source of uncertainty.

\section*{AI disclosure}
OpenAI Codex was used for proof discovery, drafting, literature searches,
proof checks, and preparation of the verification code. The author is
responsible for the paper. The mathematical arguments do not depend on
the computational checks.

\end{document}